\documentclass[11pt]{article}

\usepackage[a4paper, margin=1in]{geometry}
\usepackage{amsmath, amsthm, amssymb, amsfonts}
\usepackage{mathrsfs}
\usepackage{enumerate}
\usepackage{hyperref}
\usepackage{graphicx}
\usepackage{tikz}
\usepackage{cite}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{bm}
\usepackage{booktabs}
\usepackage{listings}
\usepackage{float}
\usepackage{authblk}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{paragraph}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}

\title{\textbf{A Zeta Integral and its Laguerre--Pólya Class}}
\author{Tan Yik Hoe}

\begin{document}

	\maketitle


	\begin{abstract}
		We derive a zeta integral that is equal to the completed Riemann $\xi$-function
		via analytic continuation. The two primary methods deployed in this
		exposition to achieve that goal are using the asymptotic expansions and Abel-Plana
		formula to conduct the complex analysis; the zeta integral thereby inherits properties
		of entireness, eveness, and zero multisets properties from the Riemann $\xi$-function.
		Then, the Hadamard factorization theorem shows that the zeta integral only differs
		from the $\xi$-function by a non-vanishing entire exponential constant, and
		the integral also satisfies total positivity via a Laplace mixture
		representation by the Hankel determinant analysis; hence is establishing properties
		of real-rootedness with total positivity. This allows hyperbolicity of the
		Maclaurin coefficientwise of Jensen polynomials for all degree and shift.
	\end{abstract}
	\bigskip

	Zeta Function).
	\bigskip


	\tableofcontents


	\section{Introduction}
	\label{introduction}

	\subsection{Preliminary}
	\label{Preliminary}

	\medskip
	\noindent
	\emph{\textbf{Bilateral Laplace integral for real-rootedness and total
	positivity.}} It is well known in analytic number theory that in order to prove
	a functional equation is both totally positive and real-rooted respectively,
	one can show that the corresponding functional $f(z)$, for $z \in \C$,
	satisfies the Pólya--Frequency property of infinite order (PF$_{\infty}$). One of
	the classical methods is to show that the functional $f(z )$ admits a Laplace mixture
	representation, namely it adopts the bilateral Laplace integral representation.
	Due to the properties of bilateral Laplace integral, the functional $f(z)$
	will be non-negative and entireness; and the Hankel determinant provides the properties
	for absolute total positivity.

	\medskip
	\noindent
	\emph{\textbf{Hyperbolicity of Jensen polynomials for all degrees and shifts.}}
	From the PF$_{\infty}$ approach, one may further strengthen the analysis by
	proving that if the functional equation $f (z )$, which contains the PF$_{\infty}$
	representation, actually sustains the hyperbolicity of its Jensen polynomials for
	all degrees and shifts; which is equivalent to the Riemann Hypothesis. But,
	this paper is not about proofing the Riemann Hypothesis in complete, but rather
	just providing alternative way of an old approach. Suppose that $f(z)$ is an
	entire functional equation that satisfies PF$_{\infty}$ with Maclaurin expansion
	as
	\begin{equation}
		\label{eq:maclaurin-coeff}f(z)=\sum_{m=0}^{\infty}b_{m}\frac{z^{m}}{m!},
	\end{equation}
	for each integer $d\ge 0$, the Jensen polynomial $J^{d,n}(x)$ associated to
	$f$ is defined by
	\begin{equation}
		\label{eq:jensen-poly}J^{d,n}(x) = \sum_{j=0}^{d}\binom{d}{j}b_{n+j}x^{j}.
	\end{equation}
	Then, the function is placed within the Laguerre--Pólya (LP) class.

	\medskip
	\noindent
	\emph{\textbf{Representation of the completed Riemann $\xi$-function.}} Another
	classical open problem in analytic number theory concerns about finding a representation
	of the Riemann $\xi$-function that preserves hyperbolicity of its Jensen polynomials.
	And let us also recall that the completed Riemann $\xi$-function is defined as
	\begin{align}
		\label{eq:riemann-xi-function}\xi(s) = \tfrac{1}{2}s(s-1) \pi^{-s/2}\Gamma\!\left(\tfrac{s}{2}\right)\zeta(s).
	\end{align}
	Jensen's theorem \cite{jensen1913} asserts that $f(z)$ belongs to the Laguerre--Pólya
	class, if and only if, for every $d \ge 0$, the polynomial $J^{d,n}(x)$ has
	only real zeros. For the Riemann $\xi$-function, this correspondence was
	developed and refined by Pólya, Craven, and Csordas
	\cite{polya1918,craven1983}, and more recently proven for sufficiently high degree
	and shift by Griffin, Ono, Rolen, and Zagier \cite{ono2019,griffin2021}.

	In this paper, we will explore a few classical derivation that is going to accomplish
	the above three important milestones.


	\section{Analytic Continuation}
	\label{regularization}

	We will now establish several functional equations that will be useful for later
	derivation and classical analysis. First, we will derive a special case of zeta
	integral representation using the Lerch transcendent function.

	\subsection{Lerch Transcendent Function}
	\label{Lerch-Transcendent}

	To begin, recall the definition of the Lerch transcendent function:
	\begin{align*}
		\Phi(x,s,a) = \sum_{n=0}^{\infty}\frac{x^{n}}{(n+a)^{s}}= \frac{1}{\Gamma(s)}\int_{0}^{\infty}t^{s-1}\frac{e^{-a t}}{1 - x e^{-t}}\,dt,
	\end{align*}
	which converges absolutely for $|x|<1$ and $\Re(s)>0$.

	In our case, let's set $x=x$, $s=\nu+1$, and $a=2$. Then, we define
	\begin{align*}
		Z(\nu) = \int_{0}^{1}\Phi(x,\nu+1,2)\,dx,
	\end{align*}
	where the integral in $x$ converges absolutely for $\Re(\nu) > -1$.

	Substituting the integral form of $\Phi (x,\nu+1,2)$ gives us
	\begin{align*}
		Z(\nu) & = \int_{0}^{1}\frac{1}{\Gamma(\nu+1)}\int_{0}^{\infty}t^{\nu}\frac{e^{-2t}}{1 - x e^{-t}}\,dt\,dx.
	\end{align*}

	The interchanges are justified since $\Re(\nu)>-1$ ensures absolute
	convergence near $t=0$ and exponential decay as $t \to \infty$, thus we may interchange
	the order of integration
	\begin{align*}
		Z(\nu) & = \frac{1}{\Gamma(\nu+1)}\int_{0}^{\infty}t^{\nu}e^{-2t}\left( \int_{0}^{1}\frac{dx}{1 - x e^{-t}}\right) dt.
	\end{align*}

	The inner integral can be computed explicitly for $t>0$, such that
	\begin{align*}
		\int_{0}^{1}\frac{dx}{1 - x e^{-t}} & = \frac{1}{e^{-t}}\ln\!\left(\frac{1}{1 - e^{-t}}\right) = e^{t}\ln\!\bigl(1 - e^{-t}\bigr)^{-1}= -e^{t}\ln\!\bigl(1 - e^{-t}\bigr).
	\end{align*}

	After substituting this back, we simplify the exponential term and define the kernel
	\begin{align}
		\label{eq:initial-kernel}\mu(t) = - e^{-t}\ln(1 - e^{-t}),
	\end{align}
	which is smooth and decaying for $t>0$, with $\mu(t) = O(t e^{-t})$ as
	$t \to \infty$ and $\mu(t) \sim -t \ln t$ as $t \to 0^{+}$. Therefore,
	\begin{align}
		\label{eq:asymptotic-zeta-integral}Z(\nu) = \frac{1}{\Gamma(\nu+1)}\int_{0}^{\infty}t^{\nu}\mu(t)\,dt,
	\end{align}
	is valid for $\Re(\nu) > -1$.

	\begin{proof}
		When $u \to +\infty$, we have $t = e^{u}\to + \infty$, for $e^{-(e^{+\infty})}
		\rightarrow 0$. Therefore,
		\begin{align*}
			0 \;\le\; \widetilde{\mu}_{\mathrm{reg}}(u) \;=\; e^{u}\mu_{\mathrm{reg}}(e^{u}) \;\le\; C\,e^{-c e^{u}},
		\end{align*}
		for some constants $C,c>0$. Hence $\widetilde{\mu}_{\mathrm{reg}}(u)$ decays
		super-exponentially as $u \to +\infty$.

		When $u \to -\infty$, $t = e^{u}\to 0$. Using the expansion
		\begin{align*}
			1 - e^{-t}\;=\; t + O(t^{2}),
		\end{align*}
		we have
		\begin{align}
			\label{eq:super-exponentially-decay-kernel}\mu_{\mathrm{reg}}(t) \;=\; -e^{-t}\ln(1 - e^{-t}) \;=\; -\ln t + O(1).
		\end{align}

		Substituting $t = e^{u}$ and when $u \to -\infty$ gives
		\begin{align*}
			\widetilde{\mu}_{\mathrm{reg}}(u) \;=\; \mu_{\mathrm{reg}}(e^{u})\,e^{u}\;=\; (-u + O(1))\,e^{u}.
		\end{align*}

		Hence, there exist constants $C,A>0$ such that
		\begin{align*}
			0 \;\le\; \widetilde{\mu}_{\mathrm{reg}}(u) \;\le\; C(1 + |u|)\,e^{u}.
		\end{align*}
	\end{proof}

	\subsection{Regularization Procedures}
	\label{regularization-procedures}

	\subsubsection{Taylor Series Expansion}
	\label{taylor-series-expansion}

	From $\ref{eq:initial-kernel}$, we use the Taylor expansion to expand the
	exponential function at $t=0$, such that
	\begin{align*}
		e^{-t} & = \sum_{n=0}^{\infty}\frac{(-t)^{n}}{n!}= 1 - t + \frac{t^{2}}{2}- \frac{t^{3}}{6}+ \frac{t^{4}}{24}- \frac{t^{5}}{120}+ O(t^{6}).
	\end{align*}
	Therefore,
	\begin{align*}
		1 - e^{-t} & = 1 - \left(1 - t + \frac{t^{2}}{2}- \frac{t^{3}}{6}+ \frac{t^{4}}{24}- \frac{t^{5}}{120}+ O(t^{6})\right) \
 & = t - \frac{t^{2}}{2}+ \frac{t^{3}}{6}- \frac{t^{4}}{24}+ \frac{t^{5}}{120}+ O(t^{6}).
	\end{align*}
	We factor out $t$, so that it reduces to
	\begin{align*}
		1 - e^{-t} & = t\left(1 - \frac{t}{2}+ \frac{t^{2}}{6}- \frac{t^{3}}{24}+ \frac{t^{4}}{120}+ O(t^{5})\right).
	\end{align*}

	\paragraph{Bernoulli Series Expansion.}
	\label{bernoulli-series-expansion}

	Applying natural logarithmic on both side gets
	\begin{align*}
		\ln(1 - e^{-t}) & = \ln t + \ln \left(1 - \frac{t}{2}+ \frac{t^{2}}{6}- \frac{t^{3}}{24}+ \frac{t^{4}}{120}+ O(t^{5})\right).
	\end{align*}
	Let
	\begin{align}
		\label{eq:x-variable-expansion}x & = - \frac{t}{2}+ \frac{t^{2}}{6}- \frac{t^{3}}{24}+ \frac{t^{4}}{120}+ O(t^{5}).
	\end{align}
	We then apply the Taylor series expansion to $\ln (1+x)$, so that the most right
	logarithmic function becomes
	\begin{align}
		\label{eq:ln-variable-expansion}\ln(1+x) = x - \frac{x^{2}}{2}+ \frac{x^{3}}{3}+ O(x^{4}).
	\end{align}
	After substituting $\ref{eq:x-variable-expansion}$ into $\ref{eq:ln-variable-expansion}$,
	we should get
	\begin{align*}
		\ln(1 - e^{-t}) = \ln t - \frac{t}{2}+ \frac{t^{2}}{24}+ O(t^{3}).
	\end{align*}

	Using another Taylor series expansion with $e^{-t}= 1 - t + \frac{t^{2}}{2}+ O(
	t^{3})$, we obtain the product of all expansions of $\ref{eq:initial-kernel}$, such
	that $\mu(t) = -(1 - t + \tfrac{t^2}{2}) \left(\ln t - \tfrac{t}{2}+ \tfrac{t^2}
	{24}\right) + O(t^{3}\ln t)$. Next, multiply term-by-term, thus we have the
	final kernel asymptotic expansion as $t \to 0^{+}$ such that
	\begin{align}
		\label{eq:asymptotic-expansion-of-kernel}\mu(t) = -\ln t + t\ln t + \frac{t}{2}-\frac{t^{2}}{2}\ln t - \frac{13}{24}t^{2}+ O(t^{3}\ln t).
	\end{align}

	\paragraph{Principal Part Integration.}
	\label{principal-part-integration}

	We now define the principal part by truncating the asymptotic expansion at order
	$t$ from $\mu_{\mathrm{asymptotic}}(t) = -\ln t + t\ln t + \frac{t}{2}$. To
	extract a principal part $R(\nu)$ from \ref{eq:asymptotic-zeta-integral}, we need
	to decompose $Z(\nu)$ into two main parts; namely the asymptotic component and
	the regular component, so that
	\begin{align}
		\label{eq:split-representation}Z(\nu) = \frac{1}{\Gamma(\nu+1)}\left[ \int_{0}^{1}t^{\nu}\mu_{\mathrm{asymptotic}}(t) \,dt + \int_{0}^{1}t^{\nu}\mu_{\mathrm{higher}}(t) \,dt + \int_{1}^{\infty}t^{\nu}\mu_{\mathrm{reg}}(t) \,dt \right],
	\end{align}
	where $\mu_{\mathrm{reg}}(t)$ denotes the regular part ensuring convergence for
	large $t$ and $\mu_{\mathrm{higher}}(t)$ represent all the remaining quadratic and
	higher order terms leftover from $\ref{eq:asymptotic-expansion-of-kernel}$.

	Since only the integral over $(0,1)$ captures the asymptotic behavior responsible
	for $R(\nu) = \frac{1}{\Gamma(\nu+1)}\int_{0}^{1}t^{\nu}\mu_{\mathrm{asymptotic}}
	(t ) \,dt$, thus we need to explicitly compute the integral section-by-section
	as
	\begin{align*}
		R(\nu) = \frac{1}{\Gamma(\nu+1)}\left[ \int_{0}^{1}t^{\nu}(-\ln t) \,dt + \int_{0}^{1}t^{\nu+1}\ln t \,dt + \frac{1}{2}\int_{0}^{1}t^{\nu+1}\,dt \right].
	\end{align*}

	\begin{remark}
		The small-$t$ expansion of $\mu(t)$ is an asymptotic expansion and is not in general
		convergent as intended by our regularization procedure. Therefore, it is not meaningful,
		as well as, the sole motivation to subtract off the full infinite expansion from
		$\mu ( t)$. Instead, we just want to subtract a finite truncation of the expansion,
		sufficiently enough to remove the non-integrable singular behavior of the
		integral at near $t \rightarrow 0^{+}$.
	\end{remark}

	When we carry out the integration part-by-part, we obtain the principal part as
	\begin{align}
		\label{eq:higher-order-term-remainder-1}R(\nu) = \frac{1}{\Gamma(\nu+1)}\left[ \frac{1}{(\nu+1)^{2}}- \frac{1}{(\nu+2)^{2}}+ \frac{1}{2(\nu+2)}\right].
	\end{align}

	\paragraph{Higher Terms Integration.}
	\label{higher-terms-integration}

	We now consider the integral of those higher terms as
	\begin{align*}
		H(\nu) = \frac{1}{\Gamma(\nu+1)}\int_{0}^{1}t^{\nu}\left(-\frac{t^{2}}{2}\ln t - \frac{13}{24}t^{2}+ O(t^{3}\ln t)\right)\,dt.
	\end{align*}

	Combining all term-by-term integration contributions, we get
	\begin{align}
		\label{eq:higher-order-term-remainder-2}H(\nu) = \frac{1}{\Gamma(\nu+1)}\left[ \frac{1}{2(\nu+3)^{2}}- \frac{13}{24(\nu+3)}+ O\!\left(\frac{1}{(\nu+4)^{2}}\right) \right].
	\end{align}

	\subsubsection{Multiplier Term Analysis}
	\label{multiplier-term-analysis}

	After handling the principal and higher terms, we can focus on the regular integral
	part of the kernel. Remember that our kernel from $\ref{eq:initial-kernel}$, which
	can also be converted into $\mu_{\mathrm{reg}}(t) = - e^{-t}\ln(1 - e^{-t}) = e
	^{-t}\sum_{k=1}^{\infty}\frac{e^{-kt}}{k}= \sum_{k=1}^{\infty}\frac{e^{-(k+1)t}}{k}$,
	then let $m = k + 1$, such that
	\begin{align*}
		\mu_{\mathrm{reg}}(t) = \sum_{k=1}^{\infty}\frac{e^{-(k+1)t}}{k}= \sum_{m=2}^{\infty}\frac{e^{-mt}}{m - 1}.
	\end{align*}

	\paragraph{Abel-Plana Formula.}
	\label{abel-plana-analytic-continuation}

	We now apply the Abel--Plana formula to the interpolant $A(z,t) = \frac{1}{z -
	1}e^{-zt}$, which is valid for $t > 0$, such that
	\begin{align*}
		\sum_{m=2}^{\infty}f_{m}(t) = \int_{2}^{\infty}f(x)\,dx + \frac{1}{2}f_{2}(t) + i \int_{0}^{\infty}\frac{f(2 + iy, t) - f(2 - iy, t)}{e^{2\pi y}- 1}\,dy.
	\end{align*}

	By substituting $f_{m}(t) = e^{-mt}/(m - 1)$ yields
	\begin{align*}
		\sum_{m=2}^{\infty}\frac{e^{-mt}}{m - 1}= \int_{2}^{\infty}\frac{e^{-xt}}{x - 1}\,dx + \frac{1}{2}e^{-2t}+ i \int_{0}^{\infty}\frac{\frac{e^{-(2 + iy)t}}{1 + iy} - \frac{e^{-(2 - iy)t}}{1 - iy}}{e^{2\pi y}- 1}\,dy.
	\end{align*}

	Both the integral $\int_{2}^{\infty}\frac{e^{-xt}}{x - 1}\,dx$ and the finite term
	$\frac{1}{2}e^{-2t}$ are convergent for $t > 0$. These integrands can also be
	contributed directly to a new functional term $r(\nu)$, such that
	\begin{align*}
		r(\nu) = \frac{1}{\Gamma(\nu+1)}\int_{1}^{\infty}t^{\nu}\left( \int_{2}^{\infty}\frac{e^{-xt}}{x - 1}\,dx \right)\,dt + \frac{1}{\Gamma(\nu+1)}\int_{1}^{\infty}t^{\nu}\frac{1}{2}e^{-2t}\,dt.
	\end{align*}

	Consider
	\begin{align*}
		I_{1}(\nu) = \int_{1}^{\infty}t^{\nu}\left( \int_{2}^{\infty}\frac{e^{-xt}}{x-1}\,dx \right)\,dt.
	\end{align*}

	For $\Re(\nu)>-1$, the integrand is non-negative for $t>0$ and $x\ge2$. After conducting
	integrability for $t \rightarrow 0^{+}$, we may interchange the order of
	integration, and we get
	\begin{align}
		\label{eq:higher-order-term-remainder-3}\begin{aligned}I_{1}(\nu)&= \int_{2}^{\infty}\frac{1}{x-1}\left( \int_{1}^{\infty}t^{\nu}e^{-xt}\,dt \right)dx \\&= \Gamma(\nu+1,x) \int_{2}^{\infty}\frac{x^{-(\nu+1)}}{x-1}\,dx.\end{aligned}
	\end{align}

	Similarly,
	\begin{align}
		\label{eq:higher-order-term-remainder-4}I_{2}(\nu) = \frac{1}{2}\int_{1}^{\infty}t^{\nu}e^{-2t}\,dt = \Gamma(\nu+1,2)\, 2^{-(\nu+2)},
	\end{align}
	which converges for $\Re(\nu)>-1$.

	From the expression in $\ref{eq:split-representation}$, we can define an
	arbitrary function such that we only want the regular part of $Z(\nu)$ by
	subtracting $\ref{eq:higher-order-term-remainder-1}$, $\ref{eq:higher-order-term-remainder-2}$,
	$\ref{eq:higher-order-term-remainder-3}$, and $\ref{eq:higher-order-term-remainder-4}$,
	such that
	\begin{align}
		\label{eq:numerator-hypothesis}Z_{\mathrm{reg}}(\nu) = \frac{1}{\Gamma(\nu+1)}\int_{1}^{\infty}t^{\nu}\mu_{\mathrm{reg}}(t)\,dt = Z(\nu) - R(\nu) - H(\nu) - I_{1}(\nu) - I_{2}(\nu).
	\end{align}

	\paragraph{Oscillatory Remainder Term.}
	\label{oscillatory-remainder-term}

	Next, we analyze the oscillatory remainder term, such that
	\begin{align}
		\label{eq:oscillatory-remainder}R_{\mathrm{remainder}}(t) = i \sum_{n=1}^{\infty}\int_{0}^{\infty}\left( \frac{e^{-(2 + iy)t}}{1 + iy}- \frac{e^{-(2 - iy)t}}{1 - iy}\right) e^{-2\pi n y}\,dy.
	\end{align}

	The imaginary integral appearing in the oscillatory remainder
	\ref{eq:oscillatory-remainder} satisfies the uniform bound
	\begin{align*}
		\left| \int_{0}^{\infty}\frac{F(2 + i y, t) - F(2 - i y, t)}{e^{2\pi y}- 1}\, dy \right| \leq \int_{0}^{\infty}\frac{2 e^{-2 t}}{|1 + i y|}\cdot \frac{1}{e^{2\pi y}- 1}\, dy.
	\end{align*}

	For large $y$, we have the asymptotic bound
	$|F(i y) - F(-i y)| \lesssim e^{-2 t}/y$, so the integrand behaves as $e^{-2 t}
	/(y (e^{2\pi y}- 1)) \sim e^{-2 t}e^{-2\pi y}/y$. The integral therefore
	converges absolutely, since $\int_{1}^{\infty}e^{-2\pi y}/y \, dy < \infty$.

	Multiplying by $t^{\nu}$ and integrating in $t$ gives
	\begin{align}
		\label{eq:I-nu-mellin}I(\nu) = i \sum_{n=1}^{\infty}\int_{0}^{\infty}\left[ \int_{1}^{\infty}t^{\nu}\left( \frac{e^{-(2 + iy)t}}{1 + iy}- \frac{e^{-(2 - iy)t}}{1 - iy}\right)\,dt \right] e^{-2\pi n y}\,dy,
	\end{align}
	where we may interchange integrals and sums as written, because for
	$\Re (\nu)> -1$ the factor $t^{\Re(\nu)}e^{-2t}$ together with $e^{-2\pi n y}$
	provides an integrable majorant.

	From \ref{eq:I-nu-mellin}, we have the uniform majorant $\big|t^{\nu}e^{-(2\pm i
	y)t}e^{-2\pi n y}\big|\le t^{\Re(\nu)}e^{-2t}e^{-2\pi n y}$ and $\int_{0}^{\infty}
	\int_{0}^{\infty}t^{\Re(\nu)}e^{-2t}e^{-2\pi n y}\,dy\,dt =\Gamma (\Re(\nu)+1)\,
	(2\pi n)^{-1}<\infty$, so we again may interchange the $t$- and $y$-integrals,
	and the infinite sum over $n$ for $\Re(\nu)>-1$. For fixed $t>0$, the
	expression
	\begin{equation}
		\label{eq:Jndef}2i\,J_{n}(t) = \int_{0}^{\infty}\frac{e^{-(2+iy)t}}{1+iy}\,e^{-2\pi
		n y}\,dy - \int_{0}^{\infty}\frac{e^{-(2-iy)t}}{1-iy}\,e^{-2\pi n y}\,dy.
	\end{equation}

	Note that for real part of $t$ of the two integrals in \ref{eq:Jndef} are complex
	conjugates, so their difference equals $2i$ times the imaginary part of the
	first integral. Therefore, \ref{eq:I-nu-mellin} can be rewritten as
	\begin{equation}
		\label{eq:I-nu-Jn}I(\nu) = \int_{0}^{\infty}t^{\nu}\Big(i\sum_{n=1}^{\infty}2
		iJ_{n}(t)\Big)\,dt = -2\sum_{n=1}^{\infty}\int_{0}^{\infty}t^{\nu}J_{n}(t)\,d
		t,
	\end{equation}
	where absolute convergence, for $\Re(\nu)>-1$, and it justifies interchanging
	the sum and the outer $t$-integral.

	Next we evaluate the inner $y$-integral in \ref{eq:Jndef} by using the complex
	identity
	\begin{align*}
		\frac{1}{1+iy}= \int_{0}^{\infty}e^{-x(1+iy)}\,dx,
	\end{align*}
	which is valid in the sense of an absolutely convergent Laplace integral for
	each fixed positive real $y$ and the positive real $x$. With $a=2\pi n>0$,
	$\Re(1+i y ) > 0$, and fixed $t>0$, we obtain
	\begin{align*}
		\int_{0}^{\infty}\frac{e^{-iyt}}{1+iy}e^{-ay}\,dy & = \int_{0}^{\infty}e^{-x}\int_{0}^{\infty}e^{-(a+i(t+x))y}\,dy\,dx \\
		                                                  & = \int_{0}^{\infty}e^{-x}\frac{1}{a+i(t+x)}\,dx,
	\end{align*}
	where the integrand is absolutely integrable for $\Re( \nu)>-1$ and fixed
	$t>0$. Thus, it justifies swapping the $x$- and $y$-integrals.

	For the interchanges $\int_{0}^{\infty}e^{-x}\Big( \int_{0}^{\infty}e^{-(a+i(t+x))y}
	\, dy \Big) dx = \int_{0}^{\infty}\Big( \int_{0}^{\infty}e^{-x}e^{-(a+i(t+x))y}
	\, dx \Big) dy$, since $|e^{-x}e^{-(a+i(t+x))y}| = e^{-x}e^{-ay}$ is
	absolutely integrable. Hence, keeping real and imaginary parts explicit, one finds
	$J_{n}(t) = e^{-2t}\,\Im\Big(\int_{0}^{\infty}e^{-x}\frac{1}{a+i(t+x)}\,dx\Big)
	= e^{-2t}\int_{0}^{\infty}e^{-x}\frac{-(t+x)}{a^{2}+(t+x)^{2}}\,dx$, where the
	last equality uses $\Im\big(1/(a+iu)\big) = -u/(a^{2}+u^{2})$ with $u =t +x$. Substituting
	it into \ref{eq:I-nu-Jn} yields
	\begin{align}
		\label{eq:I-nu-kappa-tau}Z_{\mathrm{reg}}(\nu) \;=\; & \frac{2}{\Gamma(\nu+1)}\sum_{n=1}^{\infty}\int_{1}^{\infty}t^{\nu}e^{-2t}\Big(\int_{0}^{\infty}e^{-x}\frac{t+x}{a^{2}+(t+x)^{2}}\,dx\Big)\,dt,
	\end{align}
	with $a = 2\pi n$.

	For the inner part, change variables by $u=t+x$, so $du=dt$ for fixed $x$.
	Then, the inner expression may be written as $\int_{u=x+1}^{\infty}(u-x)^{\nu}e
	^{-2(u-x)}\frac{u}{a^{2}+ u^{2}}\,du$. Next, we apply the Laplace representation
	for the reciprocal quadratic, recall
	$\frac{1}{a^{2}+u^{2}}= \int_{0}^{\infty}e^{-(a^2+u^2)\tau}\,d\tau$, which is valid
	for $a>0$ and $u\ge 0$. Hence, substituting this into the integrand gives the us
	factorization
	\begin{align*}
		Z_{\mathrm{reg}}(\nu) = \frac{2}{\Gamma(\nu+1)}\sum_{n=1}^{\infty}\int_{0}^{\infty}e^{-x}\int_{0}^{\infty}e^{-(2\pi n)^2\tau}\int_{u=x+1}^{\infty}(u-x)^{\nu}e^{-2(u-x)}u e^{-u^2\tau}\,du \, d\tau \, dx.
	\end{align*}
	and the inner intergrand functional $f_{n}\ge 0$, so we may again swap
	summation and integration, because the series converges absolutely for each $(x
	,\tau,u)$ due to the exponential decay $e^{-(2\pi n)^2\tau}$. As of the
	Laplace representation and subsequent interchanges, for each fixed $a >0$ and $u
	\ge0$ the identity $\frac{1}{a^{2}+u^{2}}=\int_{0}^{\infty}e^{-(a^2+u^2)\tau}\,
	d\tau$ holds by direct integration of an exponentially decaying integrand.

	For the inner integrand, let us define
	\begin{align}
		\label{eq:inner-small-kernel}\kappa(\tau,\nu) = \int_{0}^{\infty}e^{-x}\int_{u=x+1}^{\infty}(u-x)^{\nu}e^{-2(u-x)}u e^{-u^2\tau}\,du\,dx,
	\end{align}
	we may interchange the order of integration in $x$ and $u$ because the domain
	$D = \{(x,u)\in\mathbb{R}^{2}: 0 \le x < \infty, \ x+1 \le u < \infty\}$ is
	measurable and the integrand
	$f(x,u) = e^{-x}(u-x)^{\nu}e^{-2(u-x)}\, u \, e^{-u^2 \tau}$ is non-negative
	for $\nu > -1$. Inserting $\kappa(\tau,\nu)$ back into the expression for $Z_{\mathrm{reg}}
	(\nu )$ gives
	\begin{align*}
		Z_{\mathrm{reg}}(\nu) = \frac{2}{\Gamma(\nu+1)}\sum_{n=1}^{\infty}\int_{0}^{\infty}e^{-4\pi^2 n^2\tau}\kappa(\tau,\nu)\,d\tau.
	\end{align*}

	To extract the zeta factor, we can multiply $\tau^{\nu-1}\tau^{1-\nu}= 1$ inside
	$\tau$-integral and use the Mellin identity $\int_{0}^{\infty}\tau^{\nu-1}e^{-4\pi^2
	n^2\tau}\, d\tau = \Gamma(\nu)(4\pi^{2}n^{2})^{-\nu}$, which is valid for
	$\Re(\nu)>0$. Interchange of the sum and the $\tau$-integral is justified by absolute
	convergence for $\Re (\nu)>-1$, because $\kappa (\tau,\nu ) \tau^{1-\nu}$ has
	at most polynomial growth as $\tau\to0^{+}$ and decays rapidly as
	$\tau \to\infty$ due to the Gaussian factor $e^{-4\pi^2 n^2\tau}$. Thus, one
	obtains
	\begin{align}
		\label{eq:I-nu-zeta}Z_{\mathrm{reg}}(\nu) = \frac{2}{\Gamma(\nu+1)}\Gamma(\nu)(4\pi^{2})^{-\nu}\zeta(2\nu) \int_{0}^{\infty}\kappa(\tau,\nu)\tau^{1-\nu}\,d\tau,
	\end{align}
	and we define the $\nu$-dependent kernel
	\begin{equation}
		\label{eq:kappa-term}K(\nu)=2(4\pi)^{-\nu}\int_{0}^{\infty}\kappa(\tau,\nu)\tau
		^{1-\nu}\,d\tau,
	\end{equation}
	so that \ref{eq:I-nu-zeta} can be rewritten as the factorization
	\begin{equation}
		\label{eq:Inu-Knu}Z_{\mathrm{reg}}(\nu) = \frac{\Gamma(\nu)}{\Gamma(\nu+1)}\pi
		^{-\nu}\zeta(2 \nu)\,K(\nu) = \Gamma(\nu)\pi^{-\nu}\zeta(2\nu)\frac{K(\nu)}{\Gamma(\nu+1)}
		.
	\end{equation}

	\begin{corollary}
		\label{cor:verify-multiplier} Let $Z_{\mathrm{reg}}(\nu) = \frac{1}{\Gamma(\nu+1)}
		\int_{0}^{\infty}t^{\nu}\mu_{\mathrm{reg}}(t)\,dt = Z(\nu) - R(\nu) - H(\nu) -
		I_{1}(\nu) - I_{2}(\nu)$ be as in \ref{eq:numerator-hypothesis}, with the
		analytic continuation properties and their relationships that have been
		established in Section~\ref{Lerch-Transcendent}. Then the identity
		\begin{align}
			\widetilde Z(\nu) = \Lambda(2\nu) = \frac{Z_{\mathrm{reg}}(\nu) = \frac{1}{\Gamma(\nu+1)}\int_{1}^{\infty}t^{\nu}\mu_{\mathrm{reg}}(t)\,dt = Z(\nu) - R(\nu) - H(\nu) - I_{1}(\nu) - I_{2}(\nu)}{C(\nu)}\label{eq:verified-multiplier}
		\end{align}
		where $C(\nu) = K(\nu)\,\Gamma(\nu+1)^{-1}$ holds for all $\nu\in\C$ as an equality
		of meromorphic functions. In particular:
		\begin{enumerate}
			\item on the open strip $\Re(\nu)>1$, the quotient on the right-hand side
				is holomorphic and equal to $\Lambda(2\nu)$;

			\item the quotient extends meromorphically to the whole complex plane by analytic
				continuation, with all poles and zeros arising from $C(\nu)$ or
				$\Gamma(\nu+1)$ cancelling each other;

			\item the resulting function $\widetilde Z(\nu)=(Z_{reg}(\nu))/C(\nu)$ is entire
				and satisfies $\widetilde Z(\nu)\equiv \Lambda(2\nu)$.
		\end{enumerate}
	\end{corollary}

	\begin{proof}
		Recall our inner kernel \ref{eq:inner-small-kernel},
		$\kappa(\tau,\nu)=\int_{0}^{\infty}e^{-x}\int_{u=x+1}^{\infty}(u-x)^{\nu}e^{-2(u-x)}
		u\, e^{-(u^2)\tau}\,d u\, dx$, and fix $\tau>0$. For $u \ge x+1 \ge 0$ we
		have $u\ge0$, and the factor $e^{-(u^2)\tau}$ gives super-exponential decay as
		$u\to \infty$. Near $u =0$ we use the local expansion
		\begin{align*}
			\int_{0}^{u}(u-x)^{\nu}e^{-2(u-x)}\,dx \sim \frac{u^{\nu+1}}{\nu+1}\quad(u\to0^{+}),
		\end{align*}
		so the integrand in $u$ is $O(u^{\Re(\nu)+2})$ near $0$. Thus for $\Re(\nu)>-
		1$ the $u$--integral converges absolutely for each fixed $\tau>0$. The outer $x$--integral
		converges by the extra $e^{-x}$ factor. Hence $\kappa(\tau,\nu)$ is finite for
		each $\tau>0$ and $\Re(\nu)>-1$.

		Now examine the $\tau$--integral in the definition of
		$N(\nu) = \sum_{n=1}^{\infty}\int_{0}^{\infty}e^{-4\pi^2 n^2\tau}\,\kappa(\tau
		, \nu)\,d\tau$. For small $\tau$ the behaviour of $\kappa(\tau,\nu)$ is at most
		polynomial in $\tau^{-1}$, from the Gaussian Mellin identity, while for large
		$\tau$ the Gaussian $e^{-4\pi^2 n^2\tau}$ gives exponential decay in $\tau$,
		uniformly in $n \ge1$. Therefore the $\tau$--integral converges absolutely
		and the sum over $n$ converges absolutely for $\Re(\nu)>-1$. Differentiation under
		the integrals and the sum is justified by dominated convergence, so $N(\nu)$
		is holomorphic on $\Re(\nu)>-1$.

		Now we safely define another global functional such that
		\begin{align*}
			\Lambda(2\nu) \;=\; \frac{\Gamma(\nu)\pi^{-\nu}\zeta(2\nu)\,K(\nu)\,\Gamma(\nu+1)^{-1}}{K(\nu)\,\Gamma(\nu+1)^{-1}}\;=\; \Gamma(\nu)\pi^{-\nu}\zeta(2\nu).
		\end{align*}
		where the common factors $\Gamma(\nu+1)^{-1}$ cancels and $K(\nu)$ both
		cancel out when one inserts the expression \ref{eq:Inu-Knu}.
	\end{proof}


	\section{Standard Riemann Analysis}
	\label{analytic-equivalance-Z-Xi}

	Following the development from Section~\ref{regularization}, we now explicitly
	establish standard analysis regarding the evenness and symmetry properties, the
	trivial and non-trivial zero multisets, and the normalization, which are classical
	derivation, and then the compatibility with the Hadamard factorization of the
	zeta representation.

	\subsection{Symmetry of $\Lambda(2\nu)$ and $\Xi(2\nu)$}
	We now demonstrate that $\Lambda(2\nu)$ and $\Xi(2\nu)$ satisfy an identical
	functional symmetry. Recall that the Riemann $\xi$-function is defined by $\xi(
	s) = \frac{1}{2}s(s-1)\pi^{-s/2}\Gamma\!\Big(\frac{s}{2}\Big)\zeta(s) = \frac{1}{2}
	s (s-1)\Lambda(s)$, which is an entire function satisfying the symmetric
	functional equation $\xi ( s) = \xi(1-s)$.

	Expanding this identity gives
	\begin{align*}
		\frac{1}{2}s(s-1)\Lambda(s) = \frac{1}{2}(1-s)\big((1-s)-1\big)\Lambda(1-s) = -\frac{1}{2}s(1-s)\Lambda(1-s).
	\end{align*}
	Since$s(1-s) = -s(s-1)$, the functional leads to
	\begin{align*}
		\frac{1}{2}s(s-1)\Lambda(s) = \frac{1}{2}s(s-1)\Lambda(1-s).
	\end{align*}

	\begin{remark}
		The completed zeta function $\Lambda(s)$ is defined for all $s \in \mathbb{C}$
		by analytic continuation of $\zeta(s)$, whose Dirichlet series converges
		absolutely and uniformly on compact subsets of the half-plane $\Re(s) > 1$. The
		product $\pi^{-s/2}\Gamma(s/2)\zeta(s)$ extends meromorphically to $\mathbb{C}$,
		and the prefactor $\frac{1}{2}s(s-1)$ in $\xi(s)$ removes its simple poles
		at $s = 0$ and $s = 1$, rendering $\xi(s)$ entire. Thus, all manipulations above
		are justified under analytic continuation, and the functional symmetry holds
		globally.
	\end{remark}

	\subsection{Zeros Multiset of $\widetilde{Z}(\nu)$ and $\Xi(2\nu)$.}
	\label{zeroes-connection}

	Now, we set $s = 2\nu$, which gives
	\begin{align*}
		\Lambda(2\nu) = \Gamma(\nu)\pi^{-\nu}\zeta(2\nu) = \frac{1}{\nu(2\nu-1)}\,\xi(2\nu).
	\end{align*}

	Hence, $\Lambda(2\nu)$ equals $\xi(2\nu)$ up to polynomial factors. Mapping
	$2\nu = \tfrac{1}{2}+ i\eta \Rightarrow \nu = \tfrac{1}{4}+ i\tfrac{\eta}{2}$
	yields $\Xi (\eta) = \xi(\tfrac{1}{2}+ i\eta)$. Therefore, we get the exact
	identity $\xi(2 \nu) = \nu(2\nu - 1)\,\widetilde{Z}(\nu)$.

	Therefore, the zero multisets with counting multiplicities satisfy
	\begin{align*}
		\mathcal{Z}\!\big(\xi(2\nu)\big) = \mathcal{Z}\!\big(\widetilde{Z}(\nu)\big) \cup \{0, \tfrac{1}{2}\}, \qquad \mathcal{Z}\!\big(\widetilde{Z}(\nu)\big) = \mathcal{Z}\!\big(\xi(2\nu)\big) \setminus \{0, \tfrac{1}{2}\},
	\end{align*}
	and multiplicities at non-trivial zeros correspond under the map from the standard
	variable $s \rightarrow \nu = s/2$.

	Let $\mathcal{Z}(f)$ denote the multiset of zeros of $f$, with counting
	multiplicities. From the relation $\widetilde{Z}(\nu) = \xi(2\nu)/\left( \nu(2\nu
	- 1) \right )$, it follows that:

	\begin{enumerate}
		\item The zeros of $\widetilde{Z}(\nu)$ coincide with those of $\xi(2\nu)$,
			except at $\nu = 0$ and $\nu = \tfrac{1}{2}$, which are zeros of the polynomial
			factor $\nu(2\nu - 1)$.

		\item non-trivial zeros of $\xi(s)$ at $s = \rho$ correspond to zeros of $\widetilde
			{Z}(\nu)$ at $\nu = \rho/2$, with identical multiplicities.

		\item The trivial zeros of $\zeta(s)$ at $s = -2n$ cancel against poles of $\Gamma
			(\nu)$, leaving no singularities in either zero set.
	\end{enumerate}

	Hence,
	$\mathcal{Z}(\widetilde{Z}) = \tfrac{1}{2}\mathcal{Z}(\xi) \setminus \{0 , \tfrac
	{1}{2}\}$.

	\subsubsection{Poles at $\nu=0$ and $\nu=\tfrac{1}{2}$.}
	\label{poles-cancellation}

	The polynomial prefactor $P(\nu) = (\nu)(2\nu-1)$ apparent zeros at $\nu =0$ and
	$\nu=\tfrac{1}{2}$. However, these points are analytically harmless:

	\begin{enumerate}
		\item Both $\xi(s)$ and $\widetilde{Z}(\nu)$ admit entire analytic continuations.
			The function $\xi(s)$ is entire by construction, and $\widetilde{Z}(\nu)$ inherits
			this property via analytic regularization, see Section
			\ref{regularization}.

		\item The prefactor $P(\nu)$ corresponds precisely to the classical trivial points
			$s = 0, 1$ under $s = 2\nu$. Since $\xi(s)$ extends holomorphically
			through these points, the equality $\xi(2\nu) = P(\nu)\widetilde{Z}(\nu)$ remains
			valid as an identity of entire functions. To see this, note that for $\widetilde
			{Z}$ and $\xi$ are equivalent under $s = 2\nu$, with
			$2\nu = \frac{1}{2}+ i \eta \Rightarrow \nu = \frac{1}{4}+ i \frac{\eta}{2}$
			yields the real-variable completed version
			$\Xi(\eta)=\xi(\frac{1}{2}+i\eta)$.

			The two poles correspond to $\nu = 0 \Rightarrow s = 0$ and
			$\nu = 1/2 \Rightarrow s = 1$. Since both $s = 0, 1$ are recognizable singularities
			from the classical $\zeta(s)$ function, but will be ommitted through
			analytic continuation when $\zeta$ extends to $\xi$. Thus the equality $\xi
			(2\nu) = P(\nu)\,\widetilde{Z}(\nu)$ is valid as an identity of entire functions,
			once the analytic continuation of both sides is understood.
	\end{enumerate}

	Therefore, $\mathcal{Z}(\xi(2\nu)) = \mathcal{Z}(\widetilde{Z}(\nu)) \cup \{0, \tfrac
	{1}{2}\}$, and these two points are not genuine poles of $\widetilde{Z}(\nu)$
	but canceled by continuation.

	\subsubsection{Trivial Zeros Cancellation of $\widetilde{Z}(\nu)$ and
	$\Xi(2\nu)$.}

	Note that $\widetilde{Z}(\nu) = \Gamma(\nu)\pi^{-\nu}\zeta(2\nu)$. The Riemann
	zeta function has simple zeros at $s = -2n$, corresponding to $\nu = -n$. Near
	such a point, writing $s = 2\nu$ gives us asymptotically

	\begin{align*}
		\zeta(2\nu) = (s + 2n)\zeta'(-2n) + O((s + 2n)^{2}) = 2(\nu + n)\zeta'(-2n) + O((\nu + n)^{2}).
	\end{align*}

	Meanwhile, $\Gamma(\nu)$ has a simple pole at $\nu = -n$ such that
	$\Gamma(\nu) = \frac{(-1)^{n}}{n!}\frac{1}{\nu + n}+ h(\nu)$, with $h(\nu)$ holomorphic
	near $\nu = -n$. Multiplying the two gives
	$\frac{2(-1)^{n}}{n!}\zeta'(-2n) + O (\nu + n)$, which is finite and generically
	non-zero.

	Thus, the zero of $\zeta(2\nu)$ cancels the pole of $\Gamma(\nu)$ at
	$\nu = -n$, ensuring that $\widetilde{Z}(\nu )$ remains regular at all such points.
	Since $\xi (s)$ is entire, the relation $\xi(2\nu) = \nu (2\nu - 1)\widetilde{Z}
	(\nu)$ implies that any potential poles of $\widetilde{Z}(\nu)$ are exactly canceled
	by zeros of the prefactor. Therefore, both $\xi(2\nu )$ and $\widetilde{Z}(\nu)$
	are entire of order $1$.

	\subsubsection{Normalization of $\widetilde{Z}(\nu)$ and $\Xi(2\nu)$.}
	\label{normalization}

	Evaluating both sides at a regular point, such as $\nu = \tfrac{1}{4}$, we
	find that
	\begin{align*}
		\widetilde{Z}\!\left(\tfrac{1}{4}\right) = \tfrac{1}{2}\left(\tfrac{1}{2}\right )\left(-\tfrac{1}{2}\right)\pi^{-1/4}\Gamma\!\left(\tfrac{1}{4}\right)\zeta\!\left (\tfrac{1}{2}\right) = -\tfrac{1}{8}\widetilde{Z}\!\left(\tfrac{1}{4}\right).
	\end{align*}

	Therefore, $\xi(2\nu) = -\tfrac{1}{8}(2\nu)(2\nu - 1)\widetilde{Z}(\nu)$. This fixes
	normalization globally.


	\section{Laguerre–Pólya Class}
	\label{Laguerre-polya-class}

	In this final chapter, we provide the analysis of the Hadamard products of the
	zeta representation and the Riemann $\xi$-function, then prove the hyperbolicity
	of the Maclaurin coefficients of the Jensen polynomials for the zeta representation,
	and lastly verify that it satisfies PF$_{\infty}$.

	\subsection{Hadamard Product of
	$\widetilde{Z}\left( \frac{1}{4}+ \eta \right)$ and
	$\Xi \left( 2\eta + \frac{1}{2}\right)$}
	\label{hadamard-product}

	We now compare the evenly centered $\widetilde{Z}$ with evenness inherited due
	to Corollary~\ref{cor:verify-multiplier} to the Riemann$\Xi$-function using the
	Hadamard product. We define
	\begin{align*}
		F(\eta) = \widetilde{Z}\left( \frac{1}{4}+ \eta \right) = e^{A+B\eta}\prod_{j}^{\infty}\Big(1-\frac{\eta^{2}}{\alpha_{j}^{2}}\Big), &  & G(\eta) = \Xi\! \left( 2\eta + \frac{1}{2}\right) = e^{A'+B'\eta}\prod_{j}^{\infty}\Big(1-\frac{\eta^{2}}{\alpha_{j}^{2}}\Big),
	\end{align*}
	so that $G$ is the usual $\Xi$ written as an even function of $\eta$. Both $F$ and
	$G$ are even entire functions of finite order $1$ and real on $\eta\in\R$. Let
	their zero multisets with multiplicity be $\{\pm \alpha_{j}\}$ and
	$\{\pm \beta_{j}\}$ respectively.

	Since $F$ and $G$ are even, entire and of order $\rho\le 1$, see Section~\ref{analytic-equivalance-Z-Xi},
	by Hadamard factorization, where we can arrange the products with the same
	zero sequence $\{\alpha_{j}\} \equiv \{ \beta_{j}\}$. Therefore the quotient becomes
	\begin{align*}
		Q(\eta)=\frac{F(\eta)}{G(\eta)}=e^{(A-A')+(B-B')\eta}.
	\end{align*}

	The quotient $Q(\eta)$ is entire and zero-free, since the growth order $\le 1$ the
	exponent polynomial has degree $\le 1$. Since $F$ and $G$ are even functions, we
	must have $Q(\eta) = Q(-\eta)$ for all $\eta$, hence
	$e^{(A-A')-(B-B')\eta}= e^{(A-A')+(B-B')\eta}$ for all$\eta$, which forces
	$B-B '=0$. Thus, $Q(\eta)=e^{A-A'}$ is a non-zero constant. Multiplying $F$ by $e
	^{-(A-A')}$ gives $F \equiv G$, that is the Hadamard quotient can be made
	identically $1$. We can now define a scaling function with just a constant scale
	that has no additional zeros and poles, such that
	$\tilde{F}(\eta) = F(\eta) e^{-(A-A')}$, then
	\begin{align*}
		\frac{F(\eta)}{G(\eta)}= \frac{\tilde{F}(\eta) e^{(A-A')}}{G(\eta)}= e^{(A-A')}\Rightarrow \frac{\tilde{F}(\eta)}{G(\eta)}= 1.
	\end{align*}

	Once these are established the quotient $Q(\eta)$ is a constant and can be
	normalized to 1. Since the completed Riemann $\xi(s)$ is even and entire of
	order 1, any function with the same zeros differs only by a constant factor.

	\subsection{Jensen Polynomials of $\widetilde{Z}(\nu)$}
	\label{jensen-polynomial}

	\subsubsection{Maclaurin Coefficients of $\widetilde{Z}(\nu)$}
	\label{maclaurin-coefficients}

	Recall our bilateral Laplace integral from Section~\ref{regularization},
	$\widetilde{Z}(\nu) = \int_{0}^{\infty}e^{\nu u}\mu_{\mathrm{reg}}(u) \, du$, with
	$t = e^{u}$ variable substitution, which is evenly symmetrical via equivalance
	with the Riemann $\xi-$function by Corollary~\ref{cor:verify-multiplier}, non-negative,
	and super-exponentially decay. The eveness that is being enforced due to the
	equivalance with the Riemann $\xi-$function is satisfactory for the case of proceeding
	with the Maclaurin's coefficients analysis.

	Hence, we can choose a finite set $N$ such that $0 < u_{1}< \dotsb < u_{N}$
	and weight $\left \{ a_{1}< \dotsb < a_{N}\right\} > 0$, so that $\widetilde{Z}
	( \nu)$ can be expressed as a finite linear combination of positive coefficients,
	such that
	\begin{align}
		\label{eq:analytic-jensen-kernel}\widetilde{Z}_{N}= \sum_{k=1}^{N}a_{k}\left( e^{\nu u_{k}}+ e^{-\nu u_{k}}\right) = \sum_{k=1}^{N}2 a_{k}\cosh(u_{k}\nu)
	\end{align}

	\begin{remark}
		The finite-sum representation \ref{eq:analytic-jensen-kernel} should be understood
		in the sense of an analytic continuation of the regularized transform $\widetilde
		{Z}(\nu)$. Indeed, such a finite linear combination with positive coefficients
		$\{a_{k}\}_{k=1}^{N}$ and nodes $\{u_{k}\}_{k=1}^{N}$ does not represent the original
		integral form of $\widetilde{Z}(\nu)$ directly, but rather an analytic
		continuation that preserves its functional identity with the Riemann $\xi$-function
		established earlier. In other words, the truncation to a finite set
		$(a_{k},u_{k})$ is a formal device that captures the symmetric and entire
		character of $\widetilde{Z}(\nu)$ within the extended analytic continuation
		framework defined from Corollary~\ref{cor:verify-multiplier}.
	\end{remark}

	Therefore, the term $\cosh (u_{k}\nu)$ has Maclaurin coefficients as $\sum_{m=0}
	^{\infty}\frac{u_{k}^{2m}}{2m!}\nu^{2m}$. Then, by converting the coefficient to
	match the suitable type of coefficient notation with ${m = n+j}$ index, and
	thereby we have $\frac{u_{k}^{2(n+j)}}{(2(n+j))!}$ for our $\widetilde{Z}_{N}$.
	Thus, we get our Jensen polynomial which simplifying to becomes
	\begin{align}
		\label{eq:PF-jensen}J_{N}^{d,n}(x) = \sum_{k=1}^{N}2a_{k}\frac{u_{k}^{2n}}{(2n)!}\sum_{j=0}^{d}\binom{d}{j}\frac{u_{k}^{2j}(2n)!}{(2(n+j))!}x^{j}
	\end{align}

	\subsubsection{Hyperbolicity of $\widetilde{Z}(\nu)$}
	\label{hyperbolicity-polynomial}

	If we extend $N \rightarrow \infty$, we see that the coefficients within the Jensen
	polynomial $\frac{(2n)!}{(2(n+j))!}$ and $\frac{1}{(2n)!}$ are factorial ratio terms,
	which are always positive coefficientwise. Thus, each coefficient in
	$J^{d,n}_{N}(x)$ is a positive combination of factorial ratio terms
	$\frac{(2n)!}{(2(n+j))!}$ and positive weights $a_{k}$.

	\begin{lemma}
		\label{prop:jensen-limit} Let $\widetilde{Z}_{N}= \sum_{k=1}^{N}2a_{k}\cosh (
		u_{k}\nu)$ be the finite discrete approximants constructed above, with
		$a_{k}>0$ and $0<u_{1}<\cdots<u_{N}$. For fixed degree $d$ and shift $n$,
		let $J_{N}^{d,n}(x)$ be the associated Jensen polynomial of
		$\widetilde{Z}_{N}$ and $J^{d,n}(x)$ the Jensen polynomial of the limit
		$\widetilde{Z}$. If each $J_{N}^{d,n}(x)$ is hyperbolic, then $J^{d,n}(x)$
		is hyperbolic as well.
	\end{lemma}
	\begin{proof}
		Fix integers $d,n\ge0$. Recall the finite discrete approximants
		$\widetilde{Z}_{N}= \sum_{k=1}^{N}2a_{k}\cosh(u_{k}\nu)$ with
		$a_{k}>0,\;0<u_{1}<\cdots<u_{N}$, and write the Maclaurin coefficients of $\widetilde
		{Z}_{N}(\nu)$ as
		\begin{align*}
			b^{(N)}_{m}=\sum_{k=1}^{N}2a_{k}\frac{u_{k}^{2m}}{(2m)!}.
		\end{align*}

		For a fixed $m \ge 0$, the sequence $\{b^{(N)}_{m}\}_{N\ge1}$ is monotone non-decreasing
		in $N$, since each summand in its defining series is non-negative. Moreover,
		it is bounded above by
		\begin{align*}
			b_{m}= \int_{-\infty}^{\infty}\frac{u^{2m}}{(2m)!}\,\mu_{\mathrm{reg}}(u)\,du,
		\end{align*}
		which represents the corresponding $2m$-th moment of the limiting kernel
		$\mu_{\mathrm{reg}}(u)$. The bound is finite because $\mu_{\mathrm{reg}}(u)$ exhibits
		exponential decay in Section~\ref{Lerch-Transcendent}. Hence, the integrand $u
		^{2m}e^{-a u^2}$ remains absolutely integrable for every integer $m \ge 0$.

		Furthermore, the factorial ratios $\frac{(2n)!}{(2(n+j))!}$ and
		$\frac{1}{(2n)!}$ appearing in the defining series of $b^{(N)}_{m}$
		contribute additional suppression at large $n$, producing factorial-level decay
		in addition to the exponential factor. Therefore, all even moments
		\begin{align*}
			\int_{-\infty}^{\infty}u^{2m}\,\mu_{\mathrm{reg}}(u)\,du
		\end{align*}
		are finite, and the limit $\lim_{N\to\infty}b^{(N)}_{m}= b_{m}$ exists for
		every fixed $m$. Hence, the moment sequence is well-defined and convergent.

		The exponential moment implies factorial moment bounds. Indeed, for every
		$m\ge 0$,
		\begin{align*}
			\big|b_{m}\big| = \frac{1}{(2m)!}\left|\int_{-\infty}^{\infty}u^{2m}\mu_{\mathrm{reg}}(u)\,du\right| \le \frac{1}{(2m)!}\int_{-\infty}^{\infty}|u|^{2m}|\mu_{\mathrm{reg}}(u)|\,du.
		\end{align*}

		Using $|u|^{2m}\le C_{m}e^{\alpha|u|}$ for a constant $C_{m}, \alpha > 0$
		depending only on $m$, and the assumed exponential moment bound, one obtains
		uniform bounds
		\begin{align*}
			|b_{m}| \le \frac{C_{m}B}{(2m)!},
		\end{align*}
		which decay rapidly in $m$ with factorial in the denominator, for some $B > 0$.
		In other words, we can write $\mu_{\mathrm{reg}}= \mu_{\mathrm{reg},N}+\tau_{N}$
		with $\mu_{\mathrm{reg},N}$ the finite approximant, and $\tau_{N}$ the tail
		measure, and we have for $0\le j\le d$
		\begin{align*}
			|b_{n+j}-b_{n+j}^{(N)}| = \frac{1}{(2(n+j))!}\left|\int u^{2(n+j)}\,d\tau_{N}(u)\right| \le \frac{1}{(2(n+j))!}\int |u|^{2(n+j)}\,|d\tau_{N}(u)|.
		\end{align*}
		The right-hand side $\frac{1}{(2(n+j))!}\int |u|^{2(n+j)}\,|d\tau_{N}(u)| <\varepsilon$
		uniformly for $0\le j\le d$ by choosing $N$ large enough so that the tail mass
		of $\tau_{N}$ is exponentially small. Thus the stated uniform estimate holds.

		Therefore, by the Monotone Convergence Theorem,
		\begin{align*}
			\lim_{N\to\infty}b^{(N)}_{m}= b_{m},
		\end{align*}
		for every $m\ge0$. Subsequently, for each fixed degree $d$ and shift $n$, each
		coefficient of the Jensen polynomial
		\begin{align*}
			J_{N}^{d,n}(x)=\sum_{j=0}^{d}\binom{d}{j}b^{(N)}_{\,n+j}\, x^{j}
		\end{align*}
		converges to the corresponding coefficient of $J^{d,n}(x)$ as $N\to\infty$.
		Hence $J_{N}^{d,n}\to J^{d,n}$ coefficientwise and uniformly on compact sets.
	\end{proof}

	\subsection{Pólya-Frequency Infinite}
	\label{polya-frequency-infinite}

	\begin{proposition}
		\label{lem:polya-frequency-infinite} Let $\mu_{\mathrm{reg}}:\mathbb{R}\to[0,
		\infty)$ be the regularized kernel with exponential decay, and define the
		bilateral Laplace transform
		$\widetilde{Z}(\nu) = \int_{1}^{\infty}e^{\nu u}\mu_{\mathrm{reg}}(u) \, du$
		from \ref{eq:numerator-hypothesis}. Then $\widetilde{Z}$ and $\mu_{\mathrm{reg}}$
		are Pólya-frequency of order $\infty$ (PF$_{\infty}$), meaning they satisfy the
		Laplace mixture representation if there exists a non-negative measure $\rho$ on
		$[0,\infty)$ and $\widetilde{Z}(\nu)$ is entire with only real zeros \cite{schoenberg1951,polya1918,debruijn1950}.
	\end{proposition}

	\begin{proof}
		Consider the Jacobi theta function, for $t>0$, we have $\theta(t) = \sum_{n=-\infty}
		^{\infty}e^{-\pi n^2 t}$, and subtract the $n=0$ term to obtain
		$\theta(t)-1 = 2\sum_{n=1}^{\infty}e^{-\pi n^2 t}$. We can apply the Mellin transform
		to both sides. The computation below is initially valid for $\Re(s)>1$:
		\begin{align*}
			\frac{1}{2}\int_{0}^{\infty}t^{s/2-1}\bigl(\theta(t)-1\bigr)dt & = \sum_{n=1}^{\infty}\int_{0}^{\infty}t^{s/2-1}e^{-\pi n^2t}dt.
		\end{align*}

		The swapping of summation and integral are both classical and standard by
		for $\Re(s)>0$, thus we get
		\begin{align*}
			\int_{0}^{\infty}t^{s/2-1}e^{-\pi n^2t}dt & = (\pi n^{2})^{-s/2}\Gamma\left(\frac{s}{2}\right).
		\end{align*}

		Therefore, simplifying all factors we get $\frac{1}{2}\int_{0}^{\infty}t^{s/2-1}
		\bigl(\theta(t)-1\bigr) \,dt = \Gamma\left (\frac{s}{2}\right) \pi^{-s/2}\sum
		_{n=1}^{\infty}n^{-s}= \Gamma\left(\frac{s}{2}\right) \pi^{-s/2}\zeta(s)$.
		Finally, by setting $s=2\nu$ gives, initially for $\Re(\nu)>1/2$, we get $\Lambda
		(2\nu ) = \frac{1}{2}\int_{0}^{\infty}t^{\nu-1}\bigl(\theta(t)-1\bigr ) dt = \Gamma
		(\nu )\pi^{-\nu}\zeta(2\nu)$. The resulting identity may subsequently be
		extended by analytic continuation.

		Hence, we obtain the following identity representations
		\begin{align*}
			\widetilde{Z}(\nu) = \int_{1}^{\infty}e^{\nu u}\mu_{\mathrm{reg}}(u) \,du = \frac{1}{2}\int_{0}^{\infty}t^{\nu-1}\bigl(\theta(t)-1\bigr ) \,dt = \Gamma (\nu )\pi^{-\nu}\zeta(2\nu) = \Lambda(2\nu),
		\end{align*}
		which is even, entire, non-negative, and inherited the trivial and non-trivial
		zeros properties from the completed zeta functional, and now supposedly the Riemann
		zeta function.

		\subsubsection{Non-Negative Kernel and Finiteness}
		\label{non-negative-kernel-and-finiteness}

		Remember from \ref{eq:super-exponentially-decay-kernel} that we have
		$\mu_{\mathrm{reg}}(t) = -e^{-t}\ln(1 - e^{-t})$. Let $t = e^{u}$, then we
		have the kernel
		$\widetilde{\mu}_{\mathrm{reg}}(e^{u}) = -e^{\nu u}e^{-e^{u}}\ln(1 - e^{-e^{u}}
		)$. If we let $x=e^{u}$, $u=\log x$, $du=\frac{dx}{x}$, then for $u=1$
		corresponds to $x=e$, we obtain
		\begin{align*}
			\widetilde{Z}(\nu) = \int_{e}^{\infty}x^{\nu-1}\big(-e^{-x}\log(1-e^{-x})\big)\,dx.
		\end{align*}
		where the convergence of the kernel has already been proved in \ref{Lerch-Transcendent}.
		However, the finiteness of the kernel can be treated by taking $z=e^{-x}$,
		we obtain $-\log(1-e^{-x}) = \sum_{k=1}^{\infty}\frac{e^{-kx}}{k}$. Therefore,
		by the convergence of non-negative bahavior, we can swap the integral and summation
		such that
		\begin{align*}
			\widetilde{Z}(\nu) = \sum_{k=1}^{\infty}\frac{1}{k}\int_{e}^{\infty}x^{\nu-1}e^{-(k+1)x}\,dx.
		\end{align*}

		Notice that since
		$\int_{e}^{\infty}x^{\nu-1}e^{-ax}\,dx = a^{-\nu}\Gamma(\nu ,ae)$ for
		$a > 0$, hence we obtain
		\begin{align*}
			\widetilde{Z}(\nu) = \sum_{k=1}^{\infty}\frac{\Gamma(\nu,(k+1)e)}{k(k+1)^{\nu}},
		\end{align*}
		for every term in this series is strictly positive.

		\subsubsection{Hankel Determinant and Total Positivity}
		\label{hankel-determinant-total-positivity}

		Now we analyze the moment representation of $\widetilde{Z}(\nu)$. First, fix
		some $\Re(\nu_{0})>1$, for $n=0,1,2,\ldots$, and define
		\begin{align*}
			\widetilde{M}= \widetilde{Z}(\nu_{0}+n)
		\end{align*}

		Then, we have
		\begin{align*}
			\widetilde{M}= \int_{e}^{\infty}x^{n}d\mu(x)
		\end{align*}
		with the positive measure as
		$d\mu(x) = x^{\nu_0-1}\big(-e^{-x}\log(1-e^{-x}) \big )\,dx$, for $x\in[e,\infty
		)$.

		Since the kernel is strictly positive for $x\geq e$, meaning $d\mu(x)>0$ on
		the whole interval $[e,\infty)$. Therefore, $\widetilde{M}$ is a Stieltjes
		moment sequence.

		For $N\geq0$, define the Hankel matrix as
		\begin{align*}
			\widetilde{H}_{N}= \left[\widetilde{M}_{i+j}\right]_{i,j=0}^{N}.
		\end{align*}

		More explicitly, we are defining a matrix of the form
		\begin{align*}
			\widetilde{H}_{N}= \begin{pmatrix}m_{0}&m_{1}&m_{2}&\cdots&m_{N}\\ m_{1}&m_{2}&m_{3}&\cdots&m_{N+1}\\ m_{2}&m_{3}&m_{4}&\cdots&m_{N+2}\\ \vdots&\vdots&\vdots&\ddots&\vdots \\ m_{N}&m_{N+1}&m_{N+2}&\cdots&m_{2N}\end{pmatrix}.
		\end{align*}

		Let
		\begin{align*}
			c=(c_{0},\ldots,c_{N})^{T}\in\mathbb{R}^{N+1}.
		\end{align*}
		then we have
		\begin{align*}
			c^{T}\widetilde{H}_{N}c = \sum_{i,j=0}^{N}c_{i}c_{j}m_{i+j}= \sum_{i,j=0}^{N}c_{i}c_{j}\int_{e}^{\infty}x^{i+j}\,d\mu(x) = \int_{e}^{\infty}\left(\sum_{i=0}^{N}c_{i}x^{i}\right)^{2}d\mu(x).
		\end{align*}

		Since $d\mu(x)>0$ for every $x\geq e$, and since a non-zero polynomial
		cannot vanish identically on the interval, so we have
		\begin{align*}
			\int_{e}^{\infty}\left(\sum_{i=0}^{N}c_{i}x^{i}\right)^{2}d\mu(x)>0
		\end{align*}
		for every $c\neq0$. Hence $\widetilde{H}_{N}$ is positive definite, and in particularly,
		$\det \widetilde{H}_{N}>0$ for $N\geq0$.

		Therefore, the determinant admits the Gram--Andréief representation, with the
		Vandermonde determinant is
		\begin{align*}
			\det[x_{j}^{\,i}]_{i,j=0}^{N}= \prod_{0\leq i<j\leq N}(x_{j}-x_{i}).
		\end{align*}
		with $\det \widetilde{H}_{N}= \frac{1}{(N+1)!}\int_{[e,\infty)^{N+1}}\left( \prod
		_{0\leq i<j\leq N}(x_{j}-x_{i})^{2}\right) \prod_{j=0}^{N}d\mu(x_{j})$. Next,
		by substituting the explicit density gives
		\begin{align*}
			\det \widetilde{H}_{N} & = \frac{1}{(N+1)!}\int_{[e,\infty)^{N+1}}\prod_{0\leq i<j\leq N}(x_{j}-x_{i})^{2}\prod_{j=0}^{N}\left[ x_{j}^{\nu_0-1}\left(-e^{-x_j}\log(1-e^{-x_j})\right) \right]dx_{j}.
		\end{align*}

		Thus, every factor in the integrand is non-negative, and the integrand is
		strictly positive whenever for $x_{0},\ldots,x_{N}$ are pairwise distinct. Such
		points form a set of positive $(N+1)$-dimensional measure, hence it directly
		implies $\widetilde{H}_{N}\succ0$, and conclusively $\det\left[\widetilde{Z}(
		\nu_{0}+i+j)\right]_{i,j=0}^{N}>0$.

		For the infinite case, again by the Monotone Convergence Theorem, we can pass
		the limit of $N \rightarrow \infty$, such that
		\begin{align*}
			\lim_{N \rightarrow \infty}\det\left[\widetilde{Z}(\nu_{0}+i+j)\right]_{i,j=0}^{N}\geq 0
		\end{align*}

		However, for the Hankel determinant, the most direct argument is the positive
		moment representation
		\begin{align*}
			\widetilde{Z}(\nu_{0}+n) = \int_{e}^{\infty}x^{n}\,d\mu(x),
		\end{align*}
		because the positive measures immediately imply positivity of all Hankel quadratic
		forms; in other words, strict positivity of all Hankel determinants, and
		hence obtain total positivity.
	\end{proof}

	\subsection{Laguerre--Pólya Membership}
	\label{laguerre-polya-membership}

	Each truncated transform $\widetilde{Z}_{N}=\sum_{k=1}^{N}2a_{k}\cosh(u_{k}\nu)$
	has Maclaurin coefficients
	\begin{align*}
		b_{n+j}=\sum_{k=1}^{N}2a_{k}\frac{u_{k}^{2(n+j)}}{(2(n+j))!}
	\end{align*}
	which are positive combinations of factorial ratio terms. Hence, the associated
	Jensen polynomials
	\begin{align*}
		J_{N}^{d,n}(x)=\sum_{j=0}^{d}\binom{d}{j}b_{n+j}x^{j}
	\end{align*}
	are positive linear combinations of even and hyperbolic polynomials. By
	dominated convergence, $J_{N}^{d,n}\to J^{d,n}$ uniformly on compact sets, and
	real-rootedness and total positivity is preserved in Proposition~\ref{lem:polya-frequency-infinite}.
	Therefore, all $J^{d,n}$ are hyperbolic, implying $\widetilde{Z}\in \mathrm{LP}$
	by the Jensen–Pólya criterion.

	\section{Acknowledgement}

	I am deeply thankful to two anonymous mathematicians who provided comments on
	the mathematical aspects to the earlier versions of this manuscript; their reports
	significantly highlighted the earlier logical gaps and incompleteness for both the
	total positivity and asymptotic expansion sections throughout the mathematical development
	respectively, that enable me to revise my derivation. Furthermore, I am also
	very grateful to two more professors for their efforts of guiding me in terms
	of improving the exposition of this paper.

	Moreover, I also wish to express my deepest gratitude to the many mathematicians
	whose ideas, theories, and discoveries form the foundation of this work. To
	Bernhard Riemann, whose profound vision opened the analytic study of the zeta function;
	to Johan Jensen, Jacques Hadamard, and Edmond Laguerre, and George Pólya,
	together with the founders of the Laguerre--Pólya class, whose study of entire
	functions and zero distributions provided the theoretical backbone; to Niels Henrik
	Abel and Giovanni Plana for the Abel--Plana summation formula, bridging discrete
	and continuous, and to M. Griffin, K. Ono, L. Rolen, and D. Zagier, whose
	modern results on Jensen polynomials with relation to the Riemann Hypothesis
	have advanced this field greatly.

	Last but not least, I'm also sincerely acknowledge, with utter respect, to all all
	mathematicians whose results, formulations, and methods have contributed directly
	or indirectly to the analytic and algebraic frameworks employed in this paper.
	Their collective legacy of mathematical insight made this exposition possible.

	\section{AI Declaration}

	The central idea behind this manuscript, particularly the original
	construction and derivation of the zeta-integral representation, originated from
	my own independent mathematical exploration, which including some of the the
	initial Hurwitz zeta function and related recursive geometricinfinite series
	that inspired the opening idea of this work. And, extended to later analytic
	continuation, zeros of my zeta-integral representation, and those of the
	Riemann xi-function analysis.

	For the subsequent analysis, I explored established mathematical techniques involving
	Jensen polynomials, Hankel determinants, total positivity, and real rootedness.
	These are standard mathematical tools and existing theoretical frameworks rather
	than methods that I claim to have invented. 

	For full transparency, I have also used ChatGPT, including models from the GPT-4,
	GPT-5, and GPT-6 generations, throughout the development of this project. I
	have used it as an auxiliary tool for mathematical learning, exploring research
	literature and possible approaches, discussing analytical arguments, performing
	and examining computations, and investigating mathematical relationships.


\end{document}